\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=20mm,bottom=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,tikz,hyperref}
\definecolor{ink}{HTML}{182A39}
\definecolor{teal}{HTML}{006B68}
\definecolor{slate}{HTML}{465F6A}
\definecolor{mist}{HTML}{EAF4F1}
\definecolor{rulegray}{HTML}{B4C8CA}
\definecolor{rust}{HTML}{A04923}
\hypersetup{pdftitle={At most 80 points in a 7 by 7 by 7 grid with no three in line},
 pdfauthor={Brian Yu},pdfsubject={Discrete geometry, OEIS A399138},
 colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal}
\makeatletter
\def\ps@paper{\def\@oddhead{}\let\@evenhead\@oddhead
\def\@oddfoot{\vbox{\hsize=\textwidth\color{rulegray}\hrule height .45pt\vskip 6pt
\hbox to\textwidth{\footnotesize\sffamily\color{slate}Brian Yu\quad / \quad No three in line in a cubic grid\hfil\textbf{\thepage}}}}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\banner}[2]{\noindent{\sffamily\footnotesize\bfseries\color{teal}#1\hfill\color{slate}#2}\par\vspace{1pt}
{\color{teal}\hrule height 1pt}\vspace{11pt}}
\newcommand{\pagehead}[3]{\clearpage\banner{#1\quad / \quad #2}{OEIS A399138}
{\fontsize{21}{24}\selectfont\bfseries #3\par}\vspace{3pt}}
\newcommand{\subh}[1]{\par\addvspace{8pt}{\sffamily\bfseries\large\color{teal}#1\par}\nobreak}
\newcommand{\strong}[1]{{\sffamily\bfseries\color{teal}#1}}
\newcommand{\brief}[1]{\par\smallskip\noindent\begingroup\setlength\fboxsep{11pt}\colorbox{mist}{%
\begin{minipage}{\dimexpr\linewidth-22pt}\setlength\parskip{3pt}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\captionline}[1]{\par{\small\sffamily\color{slate}#1\par}}
\newcommand{\myref}[3]{\par\begingroup\small\hangindent=20pt\hangafter=1\makebox[20pt][l]{\strong{[#1]}}\href{#2}{#3}\par\endgroup}
\newcommand{\case}[1]{\textbf{#1.}\ }
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\{0,1,\ldots,6\}}
\newcommand{\code}[1]{\texttt{\small #1}}
\begin{document}
\color{ink}
\banner{DISCRETE GEOMETRY\quad / \quad PREPRINT}{21 DECEMBER 2026\quad / \quad V1.0}
{\fontsize{24}{28}\selectfont\bfseries At most 80 points in a \(\boldsymbol{7\times7\times7}\) grid\\
with no three in line\par}
\vspace{4pt}
{\large\textbf{Brian Yu}}\quad{\sffamily\color{slate}Independent Researcher}\par
{\small\sffamily\href{https://orcid.org/0009-0006-6784-7080}{ORCID iD \quad 0009-0006-6784-7080}}\par
\vspace{6pt}
\subh{Abstract}
How many of the 343 points in a \(7\times7\times7\) grid can one select while keeping every straight line to at most two selected points? We give a computer-assisted proof that 81 points are impossible. The main search fixes three parallel layers and bounds the four remaining layers using perpendicular sections. A separate search covers configurations with a full layer in every direction. Together with Nishida's construction of 74 points, the result places the maximum between 74 and 80. Whether 75 points are possible remains open.

\brief{\strong{Theorem 1 \quad Computer-assisted upper bound}\par
Every set of 81 distinct points in \(\G^3\) contains three points on a common straight line in \(\R^3\). Consequently,
\[
                 \boldsymbol{74\ \leq\ M(7)\ \leq\ 80}.
\]
The lower bound comes from the previously published construction [3].}

\subh{1 \quad The problem and the claim}
Write \(M(n)\) for the largest size of a subset of \(\{0,\ldots,n-1\}^3\) with no three distinct points on one line. We call such a set \emph{legal}. Three points \(p,q,r\) are collinear exactly when \((q-p)\times(r-p)=0\). For example, \((0,0,0)\), \((1,2,1)\), and \((3,6,3)\) are forbidden even though the gaps are unequal. No symmetry is required of the chosen set.

The first six values are \(1,8,16,28,40,64\) [1,2]. For side seven, recent computations include bounds of 90, 88, 87, and 84 [4,5,6,7]. Wessel reports an upper bound of 82 [8]. Our argument excludes 81 directly and uses none of those upper bounds as a premise.

A legal set stays legal when points are removed. Thus a set larger than 81 would contain a legal 81-point subset. The exclusion in Theorem 1 therefore gives the stated upper bound. A construction with 80 points would be a separate result.

\subh{How to read the proof}
Sections 2 and 3 divide the possibilities and handle two special cases. Sections 4 and 5 explain the main enumeration and why each rejection is safe. Section 6 gives the finite counts. Sections 7 and 8 describe how to check the evidence and where independent verification ends.

\pagehead{02}{CASE SPLIT}{Which layers must be considered?}
A \emph{layer} is a square obtained by holding one coordinate constant. Its seven parallel rows each contain at most two points, so a layer holds at most 14. We call a 14-point layer full. Suppose throughout the proof that a legal 81-point set exists.

\subh{2.1 \quad Choosing a direction}
\case{Case A}Each coordinate direction has a full layer. Fix one in each direction and use the perpendicular-layer search of Section 3.

Otherwise choose a direction with no full layer as the height axis. Let \(s_i\) be the count at height \(i\). Write \(d_i=13-s_i\). Then
\[
              d_i\geq 0,\qquad \sum_{i=0}^{6}d_i=7\cdot13-81=10.
\]
Every nonnegative solution gives a numerical profile, as no \(d_i\) exceeds 10. There are \(\binom{16}{6}=8{,}008\) ordered profiles. Under reflection, a fixed profile has \(2(d_0+d_1+d_2)+d_3=10\). Equivalently \(d_0+d_1+d_2\leq 5\), giving \(\binom{8}{3}=56\) fixed profiles. Pairing the rest gives \((8{,}008+56)/2=4{,}032\) profiles up to reflection.

\subh{2.2 \quad Choosing three heights}
\case{Case B}Some heights \(z,z+t,z+2t\) each have 13 points, with integer \(t>0\). Exactly 936 profiles have this property. Section 3 treats them together.

\case{Case C}For each of the other 3,096 profiles the supplied table selects one triple of equally spaced heights. Each of its three counts lies between 10 and 13 and their sum is at least 35. This is a finite statement about seven integers. The checker regenerates all profiles from the equation above, checks the chosen heights, and removes each reflection class exactly once. No optimal choice of heights is required.

\begin{center}
\begin{tikzpicture}[x=1.75cm,y=.38cm]
\foreach \i/\n in {0/11,1/12,2/12,3/11,4/10,5/12,6/13}{
 \def\shade{rulegray}\ifnum\i>0 \ifnum\i<4 \def\shade{teal}\fi\fi
 \fill[\shade] (\i-.31,0) rectangle (\i+.31,\n-9);
 \node[font=\small\sffamily\bfseries,ink] at (\i,\n-8.20) {\n};
 \node[font=\footnotesize\sffamily,slate] at (\i,-.9) {\i};}
\draw[slate] (-.6,0)--(6.6,0);
\node[font=\footnotesize\sffamily,slate,anchor=east] at (-.68,-.9) {height};
\end{tikzpicture}
\end{center}
\captionline{Figure 1. A profile from the table. The bars show counts above a baseline of nine. At heights 1, 2 and 3 the highlighted layers contain 12, 12 and 11 points. The other four layers must supply 46 points.}
\par\smallskip
Equal spacing is a device for choosing layers. Collinearity tests throughout the search allow every spacing.

\pagehead{03}{TWO SPECIAL CASES}{Extending a fixed set of points}
\subh{3.1 \quad A complete list of square layers}
In a \(7\times7\) square, process the rows in order. In the next row try zero, one, or two available sites. Remove every site in later rows collinear with two points already chosen. A pair in the same row has no effect on later rows. Stop a branch if the rows left, even at two points each, cannot supply the target. Induction on the rows shows that every legal square of the target size appears once.

\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Points & 10 & 11 & 12 & 13 & 14\\\midrule
Legal squares & 16,533,504 & 4,399,596 & 471,860 & 15,532 & 132\\
\bottomrule
\end{tabular*}
\end{center}
\subh{3.2 \quad Case A. Three perpendicular full layers}
Reflect each axis and permute the axes to place the three selected layers at coordinates \(0\leq x\leq y\leq z\leq3\). For each position triple, try the 132 full squares in each of the three planes. Require identical occupancy along each common line. Of 18,086 consistent choices, 3,251 have a legal union. The extension test below excludes all of them at target 81.

\subh{3.3 \quad Case B. Three parallel layers of size 13}
For the three heights in Section 2.2, choose the first and middle squares. If their planar sites include \(a\) and \(b\), the last square must avoid \(2b-a\) whenever it lies in the grid. This is the only possible cross-layer obstruction among those three layers. An index over the square list enumerates every compatible last square.

The same square symmetry acts on all three layers. Keep the least triple in each such orbit, allowing ties in its first component. The end squares can also be exchanged when generating triples if both orders are later tested. Reflect heights so the middle is at most 3. When the middle is 3, reflection exchanges the ends. Equal end masks also make the two orders identical. The run tested 9,445,047 placements and found no extension to 81.

\subh{3.4 \quad The extension test for both cases}
For a legal fixed set \(P\), discard \(P\) and every other site on a line through two points of \(P\) from the available set. Two available sites conflict if they are collinear with a point in \(P\). Partition available sites greedily into groups of pairwise conflicts. At most one site can be taken per group. Prune if the number of groups is below \(81-|P|\).

Order sites by group. For each possible last chosen site, include it, restrict attention to earlier compatible sites, and update conflicts with the new point. The same bound applies to each prefix. Every nonempty extension has a last site, so this recursion covers all possibilities. Both runs ended by exhaustion and were repeated with the original programs.

\pagehead{04}{MAIN ENUMERATION}{From a pair of layers to four open layers}
\subh{4.1 \quad Distinct roles of the three layers}
In Case C, a \emph{type} records the counts at the three chosen heights in increasing height order. For the search, sort these layers by decreasing count, breaking ties by height. Call the resulting squares \(A,B,C\). The first count after sorting is always 12 or 13.

Apply one common square symmetry to all seven layers so that \(A\) has the smallest 49-bit mask among its eight images. There are 59,287 such representatives for size 12 and 1,954 for size 13. We retain every orientation of \(B\) and \(C\). Requiring a separate minimum for each square could lose configurations.

\subh{4.2 \quad The exact intersection rule}
For planar sites \(a,b\) at distinct heights \(i,j\), the line through them meets a third height \(h\) at
\[
                p_h=\frac{(j-h)a+(h-i)b}{j-i}.
\]
Discard a site at \(h\) only when both coordinates of \(p_h\) are integers in the square. This also covers extrapolation. A line through two sites in a single layer stays in that layer.
\begin{center}
\begin{tikzpicture}[x=1.2cm,y=.88cm]
\foreach \i in {0,1,2,3}{
 \draw[rulegray] (-.25,\i)--(6.25,\i);
 \node[anchor=east,font=\footnotesize\sffamily,slate] at (-.35,\i) {\(h=\i\)};
 \foreach \x in {0,...,6}{\fill[slate] (\x,\i) circle (1.15pt);}}
\draw[thick,teal] (0,0)--(6,3);
\foreach \x/\y in {0/0,2/1}{\fill[teal] (\x,\y) circle (3pt);}
\foreach \x/\y in {4/2,6/3}{\draw[rust,very thick] (\x-.073,\y-.10)--(\x+.073,\y+.10) (\x-.073,\y+.10)--(\x+.073,\y-.10);}
\node[anchor=west,font=\small\sffamily,teal] at (6.65,.5) {Fixed sites};
\node[anchor=west,font=\small\sffamily,rust] at (6.65,2.5) {Excluded sites};
\end{tikzpicture}
\end{center}
\captionline{Figure 2. The line moves two columns to the right for each unit of height. The two fixed points exclude both marked sites, including the one two levels beyond the second point.}
\subh{4.3 \quad Enumerating all compatible third squares}
For each pair \(A,B\), apply the rule to all pairs of sites across those squares at the height of \(C\). The index groups candidate \(C\)'s by the first two rows. On each remaining row it marks every square that intersects the forbidden mask. Taking the complement of their union returns all legal third squares avoiding the mask. Changing the indexing orientation is undone before the square is used.

A triple can serve several profiles and placements. For a given placement, project all three pairs of layers to each open height. If \(F_h\) denotes the remaining sites, every completion must choose its layer at \(h\) inside \(F_h\).

\pagehead{05}{PRUNING RULES}{How one layer constrains the others}
\subh{5.1 \quad Capacities and profiles}
For a set \(F\) of available sites in a square, put
\[
 U(F)=\min\left\{\sum_{\text{rows }R}\min(2,|F\cap R|),\
                     \sum_{\text{columns }D}\min(2,|F\cap D|)\right\}.
\]
Every legal subset of \(F\) has at most \(U(F)\) sites. For each common placement of the three fixed layers, retain only profiles satisfying \(s_h\leq U(F_h)\) at \emph{all four} open heights. Keeping track of the same profile across the four tests matters.

\subh{5.2 \quad Perpendicular sections}
Fix one horizontal coordinate. The seven corresponding vertical sections \(S_0,\ldots,S_6\) partition the selected points. If \(u_i\) bounds the number of points in section \(i\), then
\[
         \sum_{i=0}^6 u_i\ \geq\ 81,\qquad
         |S_i|\ \geq\ 81-\sum_{j\neq i}u_j.                 \tag{1}
\]
For example, if the other six sections can hold at most 69 points together, this section must hold at least 12. We apply (1) separately along both horizontal axes. The two partitions count the same points.

Three rows of each vertical section are fixed. Index the legal squares by those rows. The other four rows must fit the available masks. For a catalogue containing all sizes from \(b\) to 14, use the maximum compatible size, or \(b-1\) if none matches. Taking the smaller of that bound and the row capacity remains safe.

The first test uses \(b=12\) and a compressed index. Each candidate sets the same bit in the tables for its four rows and their supersets. A true match therefore survives intersection. Collisions can only add possible matches. Flags for sizes at least 13 and 14 preserve upper bounds. The next test uses the actual row masks down to \(b=11\).

\subh{5.3 \quad Preserving every completion}
When the lower bound in (1) reaches 11, take the union of all compatible catalogue squares meeting that lower bound. Discard cells outside the union. For a smaller requirement this step retains the entire available section.

For a proposed horizontal square, each crossing section has one more prescribed row. Bound each such section again with this row fixed, allowing up to 10 if no larger size matches. Reject the square if either direction has total upper bound below 81. For each tested size, take the union over surviving squares. If no square supports a size, delete the corresponding profiles. An untested size retains all sites.

Every deletion preserves all completions by (1) and exact row compatibility. Repeating the tests preserves this invariant. A limit on the number of passes leaves extra work for the exact completion search.

\pagehead{06}{ENUMERATION RESULTS}{Exhaustion of the remaining profiles}
\subh{6.1 \quad Exact completion}
At an open height, try every required size among the surviving profiles. For each size enumerate legal squares inside the available mask. Process a row or column by taking zero, one, or two sites, deleting sites forbidden by newly formed lines. If the sum of line capacities equals the required size, every line must attain its capacity. In particular, a line with at most two sites left must contribute all of them.

For each completed square, keep the profiles of its size, project its pairs with earlier layers, and recurse on one fewer open layer. Every legal completion chooses one of the squares tried. Induction on the number of open layers proves exhaustiveness.

\subh{6.2 \quad Counts by type}
\captionline{Table 1. The type lists the three sizes in height order. A pair consists of the two search inputs \(A,B\). The third layer brings the count to the triples column. A start is a triple with a placement and profile group sent to exact completion.}
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Type & Profiles & Rectangles & Pairs & Triples & Starts\\\midrule
13,13,12 & 794 & 16 & 30,349,528 & 100,133,875 & 0\\
13,12,13 & 293 & 16 & 30,349,528 & 177,477,738 & 0\\
13,13,11 & 436 & 62 & 30,349,528 & 2,820,806,339 & 8\\
13,11,13 & 221 & 31 & 30,349,528 & 6,563,362,209 & 38\\
12,13,12 & 275 & 240 & 922,014,440 & 8,464,876,834 & 3\\
13,12,12 & 479 & 899 & 922,014,440 & 13,919,093,632 & 184\\
13,13,10 & 181 & 248 & 30,349,528 & 31,674,719,601 & 47\\
13,10,13 & 109 & 248 & 30,349,528 & 81,337,837,811 & 588\\
12,13,11 & 113 & 899 & 922,014,440 & 220,047,190,827 & 16\\
13,12,11 & 60 & 1,798 & 922,014,440 & 338,926,947,169 & 186\\
13,11,12 & 58 & 1,798 & 922,014,440 & 448,168,731,913 & 762\\
12,12,12 & 61 & 4,640 & 27,975,163,820 & 1,021,251,414,543 & 396\\
12,13,10 & 4 & 3,157 & 922,014,440 & 2,250,377,232,206 & 20\\
11,13,11 & 5 & 8,339 & 8,596,810,584 & 5,211,281,865,642 & 5\\
12,12,11 & 7 & 36,153 & 27,975,163,820 & 22,913,866,266,065 & 29\\
\midrule
\textbf{Total} & 3,096 & 58,544 & 70,261,322,032 & 32,548,977,956,404 & 2,282\\
\bottomrule
\end{tabular*}
\end{center}
One triple can serve several profiles and placements. The table counts generated combinations before the four open layers are tested. It omits repeated controls. The largest type, \(12,12,11\), accounts for seven profiles and about 70 percent of the generated triples.

\brief{\strong{Conclusion of the proof.} No start yielded a completion. This excludes Case C. Together with the two exclusions in Section 3 and the case split in Section 2, the computation rules out a legal 81-point set. This proves the upper bound in Theorem 1, subject to the correctness of the reported computations. \(\square\)}

\pagehead{07}{COMPUTATIONAL EVIDENCE}{Checking the search record}
\subh{7.1 \quad Coverage across three runs}
For each type, index the two input catalogues from zero. A work unit with indices \(a,b\) and lengths \(n,m\) covers \([a,a+n)\times[b,b+m)\). The checker sweeps the first coordinate at every rectangle boundary. In each strip it sorts the active intervals along the second coordinate and requires an exact partition of that entire axis. The first axis must also be covered from its first index through its last. This check does not depend on the scheduler's chosen order.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrl@{}}
\toprule
Run & Global records & Rectangles & Starts & End state\\\midrule
1 & 1 to 6,136 & 6,136 & 1,547 & Time limit\\
2 & 6,137 to 6,434 & 298 & 293 & Cancelled\\
3 & 6,435 to 58,544 & 52,110 & 442 & Remainder complete\\\midrule
Total & & 58,544 & 2,282 & All inputs covered\\
\bottomrule
\end{tabular*}
\end{center}
Only saved production records are counted. Run 2 has no final completion file. Its 11 saved parts have recorded hashes and matching log entries. The final saved rectangle of type \(12,12,12\) in that run has local index 58. Run 3 resumes at 59. The sweep verifies both boundaries across all types. The three runs supplied 301 parts in total.

\subh{7.2 \quad Checks during the computation}
The program used a single NVIDIA RTX PRO 6000 Blackwell Server Edition GPU with CPU workers. The first version performed the exact size-11 section check on the CPU. The later versions moved it to the GPU. The third also changed CPU task allocation and how some horizontal squares were enumerated. If a device buffer was too small, the program split the input and retried it before reporting a complete rectangle.

Each run compared 1,311,257 triples across all 15 types with a CPU reference on a fixed sample. Runs 2 and 3 each revisited ten earlier rectangles containing 6,801,220,589 triples. Their counters at equivalent stages and their exact-search inputs agreed. None of these comparisons increases the coverage totals.

\subh{7.3 \quad Checks using a separate implementation}
A point-by-point solver rebuilt the lines by dividing each displacement by the greatest common divisor of its coordinates. It found 16,427 forbidden triples. It checked that the first two squares of every start occurred in the recorded rectangle. For each start it reconsidered \emph{every} assigned profile of the same type and heights, without using the vertical filters.

The solver tried including and excluding individual sites, using row and column capacities with occupied sites accounted for. All 28,080 combinations of starts and profiles failed. As a positive control it completed 29 fixed points from [3] to a legal set of 74.

\pagehead{08}{REPRODUCIBILITY}{What the evidence establishes}
\subh{8.1 \quad Verification scope}
The accompanying archive includes the profile plan, the recorded work units, the three versions of the search engine, and checks of the two preliminary searches and the final starts. The command below checks files and coverage using Python 3.10 or later, with no external packages or GPU.
\brief{\code{python3 -I -B check.py}\par
\small Run in the extracted archive directory. The expected last line is\par
\code{PASS stored evidence and coverage. No search rerun.}}
An additional CPU check compares 504,210 projection entries against integer determinants. It also checks the order and row encoding of 175,936,320 vertical catalogue entries across 36 distinct height orders. The tests of the tables use the production code that builds them. The separate solver of Section 7.3 uses its own geometry and search.

The recorded intervals certify which inputs were reported as processed. There is no individual certificate for every early rejection. A complete, independent computation of the 32,548,977,956,404 triples and a formal proof in a proof assistant remain outstanding. The archive explains how to rerun the enumeration by segment.

\subh{8.2 \quad Authorship and software}
Brian Yu directed the investigation, selected the successive research goals, and set the computation and verification priorities. OpenAI's ChatGPT and Codex assisted with the mathematical arguments, implementation, execution, checks, and drafting. The separately written checks are part of the same AI-assisted project. They have not undergone independent external review.

\subh{References and computational records}
\captionline{The linked records were consulted on 21 December 2026. Reference [3] supplies the lower bound. The other numerical bounds provide context.}
\myref{1}{https://oeis.org/A399138}{A. Kudriashov. Maximum number of points in a cubic grid with no three collinear. OEIS A399138 (2026).}
\myref{2}{https://arxiv.org/abs/2609.25133}{A. Kudriashov. Certified computations on no-three-in-line problems. arXiv:2609.25133 (2026).}
\myref{3}{https://arxiv.org/abs/2612.00585}{N. Nishida. Computer-verified results on the binary rank of Kronecker powers and on point sets with no three collinear in the \(7\times7\times7\) grid. Proposition 5 and Appendix A. arXiv:2612.00585 (2026).}
\myref{4}{https://github.com/iwasborninbali/oeis-A399138/blob/main/CERTIFICATE.md}{A. Kudriashov and the Athanor lab. Computational certificate for the upper bound 90. GitHub (2026).}
\myref{5}{https://github.com/jaewoolee013/A399138-upper-bounds}{J. Lee. Upper bounds for no-three-in-line sets in two cubic grids. Version 0.2. GitHub (2026).}
\myref{6}{https://github.com/Solidarity31/AI4M/tree/main/grid7/upper-bound/upper87}{Z. Zhuang. A computer-assisted upper bound of 87. GitHub (2026).}
\myref{7}{https://github.com/umitkaanusta/no-three-in-cube/blob/845ed749fe3632cdaf525cc09c51e0462b376ef4/a7/WRITEUP.md}{\"U. K. Usta. Research notes on \(a(7)\), Section 1. GitHub, revision 845ed74 (2026).}
\myref{8}{https://doi.org/10.5281/zenodo.25446419}{E. Wessel. An upper bound of 82 for the no-three-in-line problem on the \(7\times7\times7\) grid. Version 1.0.1. Zenodo, DOI 10.5281/zenodo.25446419 (2026).}
\end{document}